\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage{microtype}
\usepackage[hidelinks,pdfencoding=auto]{hyperref}
\hypersetup{pdftitle={Intersection numbers and Riemann-Roch polynomials of hyperkahler manifolds},
  pdfauthor={Yutong Zhang and Yaoran Yang}}
\newtheorem{mainthm}{Theorem}

\newtheorem{proposition}{Proposition}[section]
\newtheorem{lemma}[proposition]{Lemma}
\newtheorem{corollary}[proposition]{Corollary}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\FF}{\mathbb F}
\newcommand{\PP}{\mathbb P}
\newcommand{\OO}{\mathcal O}
\newcommand{\td}{\operatorname{td}}
\newcommand{\NS}{\operatorname{NS}}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\Ann}{\operatorname{Ann}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}
\newcommand{\HK}{hyperk\"ahler}
\begin{document}
\title[Intersection numbers and Riemann--Roch polynomials]
{Intersection numbers and Riemann--Roch polynomials of hyperk\"ahler manifolds}
\author{Yutong Zhang}
\author{Yaoran Yang}
\address{School of Mathematics, Sichuan University, Chengdu, China}
\begin{abstract}
Let $X$ be a compact irreducible holomorphic symplectic manifold of dimension $2n$.
Suppose that $\ell,m\in H^2(X,\mathbb Z)$ satisfy $\int_X\ell^{2n}=0$
and $\int_X\ell^n m^n=a\,n!$ for an integer $1\le a\le n$.
We prove that the Beauville--Bogomolov lattice is even, that $\ell$ and $m$
span a hyperbolic plane, and that the Fujiki constant is $a(2n-1)!!$.
For $a=1$ we obtain $P_X(T)=\binom{T/2+n+1}{n}$, as conjectured by
Debarre, Huybrechts, Macr\`i, and Voisin.
For $a=2,3$ we determine the possible forms of $P_X$ and show that each
has nonreal zeros. In particular, $a=3$ is impossible for $3\le n\le6$.
We also prove that $\int_X s_4(T_X)\,\omega^{2n-4}>0$ for every
compact irreducible holomorphic symplectic manifold of dimension
$2n\ge4$ and every K\"ahler class $\omega$.
\end{abstract}
\maketitle

\section{Isotropic classes and the Riemann--Roch polynomial}\label{sec:intro}

Throughout, a \HK{} manifold is a simply connected compact K\"ahler
manifold $X$ such that $H^0(X,\Omega_X^2)$ is generated by a nowhere
degenerate two-form. Let $\dim_\C X=2n$ with $n\ge1$. Write $\Lambda=H^2(X,\Z)$ and denote by
$(\, ,\,)$ the primitive integral Beauville--Bogomolov pairing. We set
$q(v)=(v,v)$ and choose the sign for which $q$ is positive on K\"ahler
classes. The Fujiki constant $c_X$ and the Riemann--Roch polynomial
$P_X\in\Q[T]$ satisfy
\[
 \int_X\alpha^{2n}=c_X q(\alpha)^n,\qquad
 \int_X e^\alpha\td_X=P_X(q(\alpha))\qquad(\alpha\in H^2(X,\R)).
\]
In particular $\chi(X,L)=P_X(q(c_1(L)))$ for a line bundle $L$.
The leading coefficient of $P_X$ is $c_X/(2n)!$ and $P_X(0)=n+1$.

We study pairs $\ell,m\in\Lambda$ with
\begin{equation}\label{eq:hyp}
  \int_X\ell^{2n}=0,\qquad \int_X\ell^n m^n=a\,n!,\qquad a\in\Z_{>0}.
\end{equation}
Neither class need be of type $(1,1)$. The geometric model for
\eqref{eq:hyp} is a Lagrangian fibration over $\PP^n$. If $\ell$ is the
pullback of the hyperplane class and $m$ restricts to a polarization
on a smooth fiber, then $a$ is the Euler characteristic of that
polarization. In this setting $a=1$ corresponds to a principal polarization.

Debarre, Huybrechts, Macr\`i, and Voisin proved the following formula in
the presence of such a fibration and conjectured that the intersection
numbers suffice \cite[Theorem~3.1 and Conjecture~1.4]{DHMV}.

\begin{mainthm}\label{thm:A}
Suppose that \eqref{eq:hyp} holds with $a=1$. Then
\[
 P_X(T)=\binom{T/2+n+1}{n},\qquad c_X=(2n-1)!!.
\]
The lattice $\Lambda$ is even, and $\Z\ell+\Z m$ is an orthogonal
direct summand isometric to the hyperbolic plane $U$.
\end{mainthm}

As observed in \cite[Introduction, after Conjecture~1.4]{DHMV}, semiampleness of a primitive nef
isotropic line bundle $L$ gives a fibration defined by a power of $L$.
To apply \cite[Theorem~3.1]{DHMV}, one needs $L$ itself to be the
pullback of $\OO_{\PP^n}(1)$. We deduce this from results of
Engel--Mauri, Liu, and Kamenova--Verbitsky in
Section~\ref{sec:primitive}.

Debarre \cite[Conjecture~1.3]{Deb} predicts that $1\le a\le n$ forces
$a=1$ and that $X$ is of $\mathrm{K3}^{[n]}$ or $\mathrm{OG}10$ type.
This conjecture was proved by Jihao Liu \cite[Theorem~1.2]{L26},
who posted his proof on December~27, 2026.
For $b_2(X)\ge5$, Liu uses Baji's classification \cite{Baji} and the
Fujiki constants of the individual deformation types.
For $b_2(X)=4$ and $n\ge3$, he deforms $X$ to a manifold admitting
a Lagrangian fibration over $\PP^n$ and studies sections over general
lines to prove that $a\ge n+1$.
In the range $1\le a\le n$, Liu's result implies Theorems~\ref{thm:A}
and~\ref{thm:B} and rules out the cases $a=2,3$ considered in
Theorem~\ref{thm:C}.

We prove the lattice assertion of Theorem~\ref{thm:A} throughout
this range by interpolation in Theorem~\ref{thm:B}.
On a suitable projective model, $P_X(2z)$ is then the Hilbert
polynomial of a vector bundle of rank $a$ on $\PP^n$.
For $a=2,3$ its Chern classes give the restrictions in
Theorem~\ref{thm:C}. The strict inequality for $s_4(T_X)$ in
Proposition~\ref{prop:segre} excludes the boundary case
$a=3$, $n=6$. Both families of polynomials have nonreal zeros.

Baji \cite{Baji} has announced a deformation classification for
$b_2(X)\ge5$. Our arguments use the isotropic class in \eqref{eq:hyp}
and apply also when $b_2(X)=4$.

\section{Primitive isotropic line bundles}\label{sec:primitive}

The lattice $\Lambda$ is torsion-free since $X$ is simply connected.
By \eqref{eq:hyp}, $\ell\ne0$ and $q(\ell)=0$. Comparing the
coefficients of $x^ny^n$ in the Fujiki relation for $x\ell+ym$ gives
\begin{equation}\label{eq:pair}
 c_X(\ell,m)^n=a(2n-1)!!.
\end{equation}
We may assume $(\ell,m)>0$, replacing $m$ by $-m$ if necessary
when $n$ is even.

\begin{lemma}\label{lem:linear}
Let $L$ be a nef line bundle with nonzero primitive isotropic first
Chern class on a compact irreducible \HK{} manifold of dimension $2n$.
There is a Lagrangian fibration $f:X\to\PP^n$ with connected fibers
such that $L\simeq f^*\OO_{\PP^n}(1)$.
\end{lemma}
\begin{proof}
By Engel--Mauri \cite[Theorem~1.2]{EM} there is a Lagrangian fibration
$f:X\to B$ with $L^{\otimes k}\simeq f^*A$ for some $k>0$ and some
ample line bundle $A$ on $B$. Stein factorization lets us take $B$ normal with
connected fibers. Liu \cite[Corollary~1.10]{Liu} gives $B\simeq\PP^n$.
One can also combine \cite[Corollary~1.3]{Xu} with
\cite[Theorem~1.2]{LiuOrb}. These results apply to compact
\HK{} manifolds, including nonprojective ones.

Write $A\simeq\OO_{\PP^n}(d)$ with $d>0$ and $H=c_1(\OO_{\PP^n}(1))$. Then
$k c_1(L)=d f^*H$. The class $f^*H$ is primitive in $\Lambda$
by Kamenova--Verbitsky \cite[Theorem~1.6]{KV}, see also
\cite[Remark~3.5]{KOS}. The two primitive classes lie on the same ray,
so $k=d$ and $c_1(L)=f^*H$. The exponential sequence and
$H^1(X,\OO_X)=0$ give the asserted isomorphism.
\end{proof}

Set $F_n(z)=\binom{z+n}{n}$, viewed as a polynomial in $z$.
Since $f_*\OO_X=\OO_{\PP^n}$, pullback identifies the section rings.
Thus
\[
 \bigoplus_{j\ge0}H^0(X,L^{\otimes j})\simeq\C[z_0,\ldots,z_n],
 \qquad h^0(X,L^{\otimes j})=F_n(j)\quad(j\ge0).
\]

\begin{lemma}\label{lem:integral}
For $e,v\in\Lambda$ with $q(e)=0$,
\begin{equation}\label{eq:int}
 \frac1{n!}\int_X e^nv^n
 =\frac{c_X(e,v)^n}{(2n-1)!!}\in\Z.
\end{equation}
In particular, both classes in \eqref{eq:hyp} are primitive if $a\le n$.
\end{lemma}
\begin{proof}
By \cite[Lemma~2.1]{DHMV}, $P_X(q(v+te))$ is integral for every
$t\in\Z$. Its $n$th forward difference is
$n!c_X(2(e,v))^n/(2n)!$, giving \eqref{eq:int} as in
\cite[Lemma~2.2]{DHMV}. If $\ell$ or $m$ is divisible by $h>1$,
then $h^n\mid a$, whereas $a\le n<2^n$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
For $n=1$ the result follows from Riemann--Roch and the even
intersection form of a K3 surface. Suppose $n\ge2$.
By Lemma~\ref{lem:integral}, $\ell$ is primitive. Deform the marked
manifold so that $\Pic(X)=\Z\ell$, identifying line bundles with
their first Chern classes. We give the period argument since it also
applies in the smallest possible rank.

The signature of $\Lambda$ is $(3,b_2-3)$, so the existence of $\ell$
implies $b_2\ge4$. Periods orthogonal to $\ell$ correspond to oriented
positive two-planes in $\ell^\perp_\R$. Such planes span
$\ell^\perp_\R$ even locally. Indeed, a small change of either
basis vector in any direction in $\ell^\perp_\R$ preserves positivity.
For $b_2=4$ they are the lifts of the positive plane
$\ell^\perp_\R/\R\ell$. Each rational class outside $\Q\ell$ thus
imposes a proper additional orthogonality condition. Avoiding these
countably many loci and using surjectivity of the period map on the
chosen component gives the required deformation
\cite[Theorem~2.2(1)]{Survey}.

The K\"ahler cone now equals the positive cone
\cite[proof of Theorem~2.2(5)]{Survey}. Replacing $(\ell,m)$ by
$(-\ell,-m)$ if needed, we may take $\ell$ nef. Lemma~\ref{lem:linear}
realizes it as $f^*H$. The parallel translate of $m$ is integral and
still satisfies \eqref{eq:hyp}. These are precisely the conditions
on $m$ in \cite[Theorem~3.1]{DHMV}, which gives the polynomial,
the Fujiki constant, evenness and $(\ell,m)=1$.
The vectors $\ell$ and $m-q(m)\ell/2$ span a unimodular hyperbolic
plane, hence an orthogonal direct summand. Parallel transport
preserves the pairing, $c_X$ and $P_X$, proving the assertion on
the original manifold.
\end{proof}

\section{The lattice for small intersection numbers}\label{sec:lattice}

\begin{mainthm}\label{thm:B}
Suppose that \eqref{eq:hyp} holds with $1\le a\le n$. Then
\[
 |(\ell,m)|=1,\qquad c_X=a(2n-1)!!.
\]
The lattice $\Lambda$ is even, and $\Z\ell+\Z m$ is an orthogonal
direct summand isometric to $U$.
\end{mainthm}

\begin{proof}
The case $n=1$ follows from the intersection form of a K3 surface.
Let $n\ge2$ and $d=(\ell,m)>0$. Write $(\ell,\Lambda)=g\Z$ with
$g>0$. Evaluating \eqref{eq:int} on a vector pairing to $g$ with
$\ell$ shows that $a(g/d)^n$ is a positive integer. Since $g\mid d$
and $a<2^n$, we get $g=d$. Thus, as abelian groups,
$\Lambda=\Z m\oplus K$, where $K=\ell^\perp\cap\Lambda$.
The polynomial
\[
 G(t)=P_X(q(m)+2dt)
\]
is integer-valued on $\Z$ and has leading coefficient $a/n!$
by \eqref{eq:pair}.

Suppose $d>1$ and choose a prime $p\mid d$. If $d=1$ and $\Lambda$
is odd, choose $p=2$. In either case put $h=v_p(2d)$, with
$v_p(p)=1$ and $v_p(0)=+\infty$. Some $v\in\Lambda$ satisfies
$p^h\nmid q(v)$. Indeed, divisibility for every $v$ would imply
$p^h\mid 2(v,w)$ for all $v,w$ by polarization. For $p\mid d$ this
contradicts primitivity of the pairing, including when $p=2$.
In the other case it is the assumed oddness that rules out divisibility.

We claim that for some $k\in\{1,p\}$ and $z\in K$,
\begin{equation}\label{eq:shift}
 \tau=\frac{q(km+z)-q(m)}{2d}\quad\text{satisfies}\quad v_p(\tau)\le-1.
\end{equation}
Otherwise $q(km+z)\equiv q(m)\pmod{p^h}$ for both choices of $k$
and every $z$. Taking $k=p$ and $z=0$ gives $q(m)\equiv0$.
Subtraction for fixed $z$ now gives $2(p-1)(m,z)\equiv0$,
whence $2(m,z)\equiv q(z)\equiv0$. This makes $q$ vanish modulo
$p^h$ on all of $\Lambda$, a contradiction.

For every $i\in\Z$ we have
\[
 G(\tau+ki)=P_X(q(km+z+i\ell))\in\Z.
\]
Differences between this progression and $\Z$ have valuation
$v_p(\tau)$. For $u,v\ge1$ with $u+v=n+1$, interpolate on
\[
 S=\{0,\ldots,u-1\}\ \cup\ \{\tau+ki:0\le i<v\}.
\]
The leading coefficient gives
\[
 a=\sum_{x\in S}\frac{n!\,G(x)}
                  {\prod_{y\in S\setminus\{x\}}(x-y)}.
\]
At the $i$th point of the first progression the product of the
differences within that progression has absolute value
$i!(u-1-i)!$, a divisor of $(u-1)!$. On the second progression the
corresponding product divides $k^{v-1}(v-1)!$. The cross terms in
the two denominators have valuation at most $-v$ and $-u$,
respectively. Hence
\begin{equation}\label{eq:val}
 v_p(a)\ge v_p(n!)+\min\{v-v_p((u-1)!),\
                      u-v+1-v_p((v-1)!)\}.
\end{equation}

For $n\ge4$ take $v=\lceil n/3\rceil$. Then $u-v+1=n+2-2v\ge v$.
The two quotients $n!/(u-1)!$ and $n!/(v-1)!$ each contain at
least $v$ consecutive factors, giving
$v_p(a)\ge v+\lfloor v/p\rfloor$. For $v\ge2$ we have
$3^v>3v$ and $2^{v+\lfloor v/2\rfloor}>3v$ by induction.
Thus $a\ge p^{v_p(a)}>3v\ge n$.
For $n=2$ choose $(u,v)=(2,1)$ and for $n=3$ choose $(2,2)$.
In both cases \eqref{eq:val} gives $v_p(a)\ge1+v_p(n!)$,
so again $a>n$.

Consequently $d=1$ and $\Lambda$ is even. Equation~\eqref{eq:pair}
gives $c_X$. For $m'=m-q(m)\ell/2$ we have
$q(m')=0$ and $(\ell,m')=1$. The orthogonal projection
$v\mapsto(v,m')\ell+(v,\ell)m'$ preserves integrality, giving the
claimed splitting.
\end{proof}

\section{A vector bundle on projective space}\label{sec:bundle}

We assume $n\ge2$ and $1\le a\le n$ in this section. We use additive
notation for divisor classes and write $e,u$ for the two primitive
isotropic generators of a copy of $U$ with $(e,u)=1$.

\begin{proposition}\label{prop:model}
After deformation and passage to a birational model, one can arrange
that $X$ is projective, $\NS(X)=\Z e\oplus\Z u\simeq U$, and
$e=c_1(L)$ with $L=f^*\OO_{\PP^n}(1)$ for a Lagrangian fibration
$f:X\to\PP^n$. The line bundle $M$ with $c_1(M)=u$ is $f$-ample.
Every prime divisor has nonnegative $u$-coordinate, and every prime
divisor of negative square has class a positive multiple of $u-e$.
\end{proposition}
\begin{proof}
Take the summand $U$ of Theorem~\ref{thm:B}. Choose a period
orthogonal to $U$ and to no rational classes outside $U_\Q$,
using \cite[Theorem~2.2(1)]{Survey}. Indeed, $U^\perp$ has signature
$(2,b_2-4)$, and for $b_2=4$ the period plane is all of $U^\perp_\R$.
Since $U$ is saturated, the resulting N\'eron--Severi lattice is
$U$. The class $e+u$ has positive square, so $X$ is projective by
Huybrechts' criterion \cite[Theorem~2]{Huy}. Choose $e,u$ on the
boundary of the component of the positive cone in $\NS(X)_\R$ containing an ample
class.

If a prime divisor has negative square, write its class as
$D=bu-ce$ with $b,c>0$, interchanging $e,u$ if needed. By Markman's
reflection theorem \cite[Theorem~1.1]{Mark} the reflection in $D^\perp$
is integral. It sends $e$ to $(b/c)u$ and $u$ to $(c/b)e$, so $b=c$.
The two opposite rays cannot both be effective since every prime
divisor pairs positively with an ample class. This positivity also
puts every prime divisor of nonnegative square in the closed positive
cone. Thus all prime divisors have nonnegative $u$-coordinate.

Consider a small deformation $\pi:\mathcal X\to S$ preserving the
Hodge type of $e$. By local Torelli we may take $S$ to be a
contractible Stein neighborhood in the corresponding period
hypersurface. The class $e$ extends to $H^2(\mathcal X,\Z)$ by
differentiable local triviality. Its image in
\[
 H^2(\mathcal X,\OO_{\mathcal X})=H^0(S,R^2\pi_*\OO_{\mathcal X})
\]
vanishes, since the section is zero on every fiber. The exponential
sequence therefore gives a line bundle extending the class $e$.
On a very general fiber the Picard group is generated by $e$, as in
the proof of Theorem~\ref{thm:A}. The pairing with a continuous
choice of K\"ahler classes stays positive, so it is $e$ that is nef
on these fibers. By Lemma~\ref{lem:linear} and upper semicontinuity,
$h^0(X,\OO_X(e))\ge n+1$ on the central fiber.

Each component of a member of $|e|$ has $u$-coordinate zero,
so its class is a positive integral multiple of $e$. Every member of
$|e|$ is therefore reduced and irreducible. As the system has positive
dimension, it has no fixed divisor. Matsushita--Zhang
\cite[Theorem~1.2]{MZ} give a projective birational model on which
$e$ is nef. The map is an isomorphism in codimension one, and on
$H^2$ it induces parallel transport \cite[Theorem~3.1]{Survey}.
Thus the assertions about prime divisors and the invariants
$q,c_X,P_X$ persist on this model, which we again denote by $X$.

Lemma~\ref{lem:linear} gives $L=f^*\OO_{\PP^n}(1)$. For an ample
class $A=\alpha e+\beta u$ we have $\alpha,\beta>0$, so
$u+ke=\beta^{-1}A+(k-\alpha/\beta)e$ is ample for $k$ large.
This proves that $M$ is $f$-ample.
\end{proof}

\subsection{The direct image}
A general fiber $F$ is an abelian variety. Indeed, the symplectic
form identifies $\Omega_F^1$ with the trivial normal bundle of the
Lagrangian fiber, and $F$ is smooth and projective. The restriction
$M|_F$ is ample. Since $[F]=f^*H^n=e^n$, Riemann--Roch gives
\[
 \chi(F,M|_F)=\frac{1}{n!}\int_X e^nu^n=a
\]
by \eqref{eq:int} and Theorem~\ref{thm:B}. In particular this number
is independent of the ordering of the two isotropic rays.

Let $E=f_*M$. We claim that $R^if_*M=0$ for $i>0$ and that $E$ is
locally free of rank $a$. For $k\gg0$ all $(R^if_*M)(k)$ are globally
generated and have no higher cohomology. The Leray spectral sequence
identifies their spaces of sections with
$H^i(X,M\otimes L^{\otimes k})$, which vanish for $i>0$ by Kodaira
vanishing since $K_X\simeq\OO_X$. This proves the first assertion.
Matsushita's equidimensionality theorem \cite[Theorem~1]{Mat} and
miracle flatness give flatness of $f$. For each $b\in\PP^n$,
derived base change gives
\[
 E\otimes^{\mathbf L}\kappa(b)\simeq
 R\Gamma(X_b,M|_{X_b}).
\]
Here $\kappa(b)$ is the residue field of $b$ and the tensor product
is over the local ring at $b$. The left side is concentrated in
nonpositive degrees and the right
side in nonnegative degrees. In particular the first Tor group
vanishes at every $b$, proving local freeness. The calculation on
$F$ gives the rank.

\subsection{Numerical Chern roots}
For $z\in\Z$ the projection formula gives
\[
 P(z):=P_X(2z)=\chi(X,M\otimes L^{\otimes z})=\chi(\PP^n,E(z)).
\]
Write $c_i(E)=\gamma_i H^i$, where $H=c_1(\OO_{\PP^n}(1))$.
Since $a\le n$, all the $\gamma_i$ for $1\le i\le a$ are defined.
Let $r_1,\ldots,r_a$ be the roots, with multiplicity, of
\[
 T^a-\gamma_1T^{a-1}+\cdots+(-1)^a\gamma_a\in\Z[T].
\]
Hirzebruch--Riemann--Roch gives
\begin{equation}\label{eq:roots}
 P(z)=\sum_{i=1}^a F_n(z+r_i).
\end{equation}
Indeed, the splitting principle gives
$\operatorname{ch}(E)=\sum_i\exp(r_iH)$ and the identity
$\int_{\PP^n}\exp(xH)\td_{\PP^n}=F_n(x)$ holds for all $x$ by
polynomial continuation from the integers.

\subsection{Reflection symmetry}
By \cite[Proposition~2.1 and equations (5)--(7)]{Deb}, there is a
positive rational number $s=n_X$ such that
\begin{equation}\label{eq:symmetry}
 P(-s-z)=(-1)^n P(z),\qquad
 A:=\int_X\sqrt{\td_X}=\frac{a}{n!}\left(\frac{s}{4}\right)^n<1 .
\end{equation}
Here the strict upper bound uses $n\ge2$. Set $t=(s-n-1)/2$.
Since $F_n(-x-n-1)=(-1)^nF_n(x)$, reflection
$r_i\mapsto 2t-r_i$ preserves the sum in \eqref{eq:roots}.
It preserves the multiset of roots as well. In fact the coefficient
of $z^{n-j}$ determines $\sum_i r_i^j$ successively for
$1\le j\le n$, since its multiplier is $\binom nj/n!$ and all other
terms involve lower power sums. Newton's identities recover the
polynomial of degree $a\le n$.

It follows that $2t$ is a rational algebraic integer, being the sum of
a root and its reflection. Thus $s\in\Z$. If $a$ is odd, the involution
fixes at least one root, so $t\in\Z$. For $a=1$ we recover
Theorem~\ref{thm:A} from $F_n(t)=n+1$ and $t>-(n+1)/2$.
Indeed, the nonpositive integers in this range give only $0$ or $1$,
and $F_n$ increases strictly on $[0,\infty)$.

\section{The cases of rank two and rank three}\label{sec:candidates}

\begin{mainthm}\label{thm:C}
Suppose that \eqref{eq:hyp} holds with $a\in\{2,3\}$ and $a\le n$.
Write $P(z)=P_X(2z)$ and let $s$ be as in \eqref{eq:symmetry}.
There is an integer $j\ge1$ with the following properties.
For $a=2$ one has
\begin{equation}\label{eq:two}
 \begin{aligned}
 P(z)&=F_n(z+1)+F_n(z-j),\\
 s&=n+2-j>0,\qquad 3(j+1)^2<s^2+n+1.
 \end{aligned}
\end{equation}
For $a=3$ one has
\begin{equation}\label{eq:three}
 \begin{aligned}
 P(z)&=F_n(z+1)+F_n(z-j)+F_n(z-2j-1),\\
 s&=n+1-2j>0,\qquad 8(j+1)^2<s^2+n+1.
 \end{aligned}
\end{equation}
\end{mainthm}

In rank three remove one occurrence of the integral root $t$.
Denote the remaining pair in either rank by $x,y$. They are the roots
of a monic quadratic over $\Z$, and
\[
 x+y=2t,\qquad D=(x-y)^2\in\Z,\qquad D\equiv0,1\pmod4.
\]
Put $V=a^{-1}\sum_i(r_i-t)^2=D/(2a)$. In the coordinate $w=z+s/2$,
the factors of $n!F_n(z+r_i)$ are
$w+k-(n+1)/2+r_i-t$ for $1\le k\le n$.
Since $\sum_{k=1}^n(k-(n+1)/2)^2=n(n^2-1)/12$, we obtain
\begin{equation}\label{eq:center}
 \frac{n!}{a}P(w-s/2)=w^n+
 \binom n2\left(V-\frac{n+1}{12}\right)w^{n-2}
 +\text{terms of lower degree}.
\end{equation}
We first show that the two Chern roots are real. An upper bound
on $D$ will then allow us to determine the larger root from $P(0)$.

\subsection{Reality of the numerical Chern roots}
\begin{lemma}\label{lem:real}
The discriminant $D$ is nonnegative.
\end{lemma}
\begin{proof}
Jiang's expansion \cite[Appendix, Proposition~A.1]{Deb} reads
\[
 P(sT/4)=\sum_{i=0}^{\lfloor n/2\rfloor} b_i Q_{n-2i}(T),\qquad
 Q_k(T)=\sum_{r=0}^k\binom{k+r+1}{2r+1}T^r,
\]
with $b_0=A$ and $b_1>0$. The polynomial $Q_n(Y-2)$ is monic
and its coefficient of $Y^{n-2}$ is
$4\binom n2-4n(n-1)+\binom{2n-1}2=-(n-1)$.
Use $T=Y-2$ and $w=sY/4$ in \eqref{eq:center}. Dividing the
coefficient of $Y^{n-2}$ by the leading coefficient gives
\[
 \frac{16}{s^2}\binom n2\left(V-\frac{n+1}{12}\right)
 =-(n-1)+b_1/A>-(n-1).
\]
Equivalently,
\begin{equation}\label{eq:lower}
 D>\frac a2\left(\frac{n+1}{3}-\frac{s^2}{2n}\right).
\end{equation}

Suppose $D<0$ and put $d=-D$. We show that $n\ge3$ and $d\le2n-3$.
From \eqref{eq:symmetry} we have $as^n<4^nn!$, and for $a=3$
also $s\equiv n+1\pmod2$. For $2\le n\le6$ the resulting upper
bounds $s_{\max}$ and the strict bounds
$d<B=\tfrac a2(s_{\max}^2/(2n)-(n+1)/3)$ are
\[
\begin{array}{cc|ccccc}
 a & n & 2&3&4&5&6\\ \hline
 2 & s_{\max}&3&5&7&9&10\\
   & B&5/4&17/6&107/24&61/10&6\\[2pt]
 3 & s_{\max}&\text{--}&4&5&8&9\\
   & B&\text{--}&2&35/16&33/5&53/8
\end{array}
\]
The claim follows since $d\equiv0,3\pmod4$ and $d>0$.
For $n\ge7$ the estimates
\[
 n!<2(n/2)^n,\qquad n!<3(5n/12)^n
\]
hold at $7$ and follow by induction since
$(1+1/n)^n\ge(8/7)^7>12/5$. Thus $s<2n$ for $a=2$ and
$s<5n/3$ for $a=3$. In the two cases \eqref{eq:lower} gives
$d<(5n-1)/3$ and $d<19n/12-1/2$, respectively. Both bounds are
less than $2n-2$.

The Kronecker symbol $\chi_D=(D/\,\cdot\,)$ is an odd quadratic
character modulo $d$, possibly imprimitive. When $d$ is odd take
$(d-1)/2,(d+1)/2$, and when $4\mid d$ take $d/2-1,d/2+1$.
These are positive integers prime to $d$, opposite modulo $d$ and
at most $n-1$ (in the even case $d\le2n-4$).
Their character values are opposite, so some prime $p\le n-1$
dividing one of them has $\chi_D(p)=-1$.

The quadratic with roots $x,y$ is irreducible modulo $p$.
For $p=2$, the congruence $D\equiv5\pmod8$ forces both the sum
and the product of the roots to be odd. Write
$\Delta G(z)=G(z)-G(z-1)$. Since $\Delta F_n=F_{n-1}$,
\[
 (p+1)!\,\Delta^{n-p-1}P(0)=\sum_i\prod_{k=1}^{p+1}(r_i+k).
\]
The left side is divisible by $p$, since $P$ is integer-valued.
The right side is a symmetric polynomial in $x,y$ with integral
coefficients, so we may evaluate it on the two reduced roots in
$\FF_{p^2}$. These satisfy $x^p=y$ and $y^p=x$. The contribution
of the integral root in rank three vanishes. As
$\prod_{k=1}^p(T+k)=T^p-T$ in $\FF_p[T]$, the sum reduces to
\[
 (y-x)(x+1)+(x-y)(y+1)=-D\ne0
 \quad\text{in }\FF_p,
\]
a contradiction.
\end{proof}

\subsection{Strict positivity of the fourth Segre class}

The next result applies to arbitrary compact irreducible holomorphic
symplectic manifolds, independently of \eqref{eq:hyp}. We first
give the linear algebra needed to treat equality in the curvature
inequality of Fu--Wang--Wang--Zheng \cite[Proposition~2.3(i)]{FWWZ}.

\begin{lemma}\label{lem:tensor}
Let $W$ be a finite-dimensional complex vector space and
$S\in\operatorname{Sym}^4 W^*$. Suppose that
$\rk S(x,y,\cdot,\cdot)\le2$ for all $x,y\in W$.
Then $S$ is pulled back from a quotient of $W$ of dimension at most two.
\end{lemma}
\begin{proof}
If $S=0$ take the zero quotient. Otherwise put
$H(v)=S(v,v,\cdot,\cdot)$ and choose $v$ such that
$r=\rk H(v)$ is maximal and $S(v,v,v,v)\ne0$. The two conditions
define nonempty Zariski open sets, by polarization.
Let $K=\ker H(v)$ and choose a complement $U_0$ containing $v$.
The restriction $A_0=H(v)|_{U_0}$ is nondegenerate.
For $w\in W$ put $B=S(v,w,\cdot,\cdot)$ and $C=H(w)$.

For $0\ne k\in K$ restrict
$H(v+zw)=H(v)+2zB+z^2C$ to $U_0\oplus\C k$. Its determinant
vanishes identically by maximality of $r$. The linear coefficient
is $2\det(A_0)B(k,k)$, so $B|_{K\times K}=0$ by polarization.
Also $B(v,k)=H(v)(w,k)=0$. If $r=2$, complete $v$ to a basis
$v,u$ of $U_0$ and consider the mixed contraction
\[
 H(v)+zB=S(v,v+zw,\cdot,\cdot).
\]
Its rank is at most two by hypothesis. On $U_0\oplus\C k$ the
quadratic coefficient of its determinant is
$-A_0(v,v)B(u,k)^2$. Hence $B(u,k)=0$. If $r=1$, $v$ alone
spans $U_0$. Thus $B(k,\cdot)=0$ in both cases.

In the first determinant the coefficient of $z^2$ is now $\det(A_0)C(k,k)$. It follows that $C|_{K\times K}=0$.
Moreover $C(v,k)=B(w,k)=0$. If $r=2$, the coefficient of $z^4$
is $-A_0(v,v)C(u,k)^2$, so $C(u,k)=0$.
Thus $H(w)(k,\cdot)=0$ for all $k\in K$ and $w\in W$.
Polarizing in $w$ and using symmetry gives the required descent to
$W/K$.
\end{proof}

\begin{proposition}\label{prop:segre}
For every compact irreducible \HK{} manifold $X$ of dimension $2n\ge4$ and every
K\"ahler class $\omega$ on $X$,
\begin{equation}\label{eq:segre}
 \int_X s_4(T_X)\,\omega^{2n-4}
 =\int_X\bigl(c_2(T_X)^2-c_4(T_X)\bigr)\,\omega^{2n-4}>0 .
\end{equation}
\end{proposition}
\begin{proof}
By Yau's theorem, choose the Ricci-flat \HK{} metric in the given class and denote
its K\"ahler form by $\omega$. At a point $p$ put $W=T_p^{1,0}X$.
Let $R$ denote the curvature of the Chern connection, which agrees
with the Levi-Civita connection. With the conventions of
\cite[proof of Proposition~2.3]{FWWZ},
\[
 A_v=\frac{R(v,\bar v)|_W}{2\pi\|v\|^2}\quad (0\ne v\in W)
\]
is Hermitian. The parallel symplectic form pairs opposite eigenspaces,
so the eigenvalues are $\pm\lambda_i(v)$ for $1\le i\le n$.
By the projective bundle formula in that proof, the fourth
Segre form $S_4$ satisfies
\[
 S_4\wedge\omega^{2n-4}
 =\frac{\binom{2n+3}{4}}{\binom{2n}{4}}
 \left(\int_{\PP(W)}\sum_{i<j}\lambda_i(v)^2\lambda_j(v)^2
                  \,d\mu_{\rm FS}([v])\right)\omega^{2n},
\]
where $\mu_{\rm FS}$ is the Fubini--Study probability measure.
The class represented by $S_4$ is $c_2^2-c_4$ since $c_1=0$.

Suppose the integral in \eqref{eq:segre} is zero. By continuity and
nonnegativity we have $\rk R(v,\bar v)|_W\le2$ for every $v$ at
every point. Each $3\times3$ minor is a polynomial in the coordinates
of $v$ and $\bar v$. Substituting $v=b+\mathrm i c$,
$\bar v=b-\mathrm i c$ gives the zero polynomial for real $b,c$.
The substitution is invertible over $\C$, so the same rank bound
holds for $R(x,\eta)|_W$ with $x\in W$ and $\eta\in\bar W$ independent.

Let $I$ be the given complex structure and $J$ a parallel complex
structure anticommuting with $I$. Its complex-linear extension
identifies $W$ with $\bar W$. With $g$ the complex-bilinear
extension of the metric, define
\[
 S(x,y,z,w)=g(R(x,Jy)z,Jw)\qquad(x,y,z,w\in W).
\]
The K\"ahler symmetries for $I$ give invariance under interchanging
$x,z$ and under interchanging $y,w$. The identity
$R(Jx,Jy)=R(x,y)$ and skew-symmetry give $R(x,Jy)=R(y,Jx)$.
These transpositions generate the symmetric group. The pairing
$g(\cdot,J\cdot)$ on $W$ is nondegenerate, so each contraction
$S(x,y,\cdot,\cdot)$ has rank at most two.

By Lemma~\ref{lem:tensor} there is a subspace $K\subset W$ of
codimension at most two such that $R(k,\eta)|_W=0$ for every
$k\in K$ and $\eta\in\bar W$. Thus each entry of the curvature
matrix belongs to $\Ann(K)\otimes\bar W^*$. Any wedge product
of three such entries vanishes since $\dim\Ann(K)\le2$.
In particular the Chern--Weil forms for $c_2^2$ and $c_4$ vanish
at every point.

This contradicts the factorization of Nieper-Wi{\ss}kirchen
\cite[Theorem~2.5]{BS}. Indeed, with $z=q(\alpha)/2$ it gives
\[
 \int_X e^\alpha\sqrt{\td_X}
    =\frac{2^nc_X}{(2n)!}(z+\rho)^n
 \qquad\text{for some }\rho>0 .
\]
Here positivity of $\rho$ also follows by comparing the coefficient
of $z^{n-1}$ with that of $P_X(2z)$, which is positive
\cite[Section~2.2]{DHMV}. The coefficient of $z^{n-2}$ is positive,
whereas the vanishing just proved forces it to be zero since
$5760(\sqrt{\td_X})_4=7c_2^2-4c_4$. Subscripts on Todd classes
denote complex codimension.
\end{proof}

\subsection{An upper bound for the discriminant}
We return to the hypotheses of Theorem~\ref{thm:C}.
Write $B_2=[z^{n-2}]P(z)$ and let $B'_2$ be the corresponding
coefficient of $\int_X e^\alpha\sqrt{\td_X}$ for $z=q(\alpha)/2$.
By \eqref{eq:center}, the coefficient of $z^{n-1}$ in $P$ is
$(a/n!)ns/2$. The corresponding coefficient for the square root
is half as large since $(\sqrt{\td_X})_2=(\td_X)_2/2$.
Thus $\rho=s/4$ in the factorization above and
\[
 \begin{aligned}
 B_2&=\frac{a}{n!}\binom n2
       \left(\frac{s^2}{4}+\frac{D}{2a}-\frac{n+1}{12}\right),\\
 B'_2&=\frac{a}{n!}\binom n2\frac{s^2}{16}.
 \end{aligned}
\]
Since $720(\td_X)_4=3c_2^2-c_4$, we have
$5760(\sqrt{\td_X})_4-1080(\td_X)_4=\frac52(c_2^2-c_4)$.
Thus for a K\"ahler class $\omega$,
\[
 (5760 B'_2-1080 B_2)\left(\frac{q(\omega)}2\right)^{n-2}
 =\frac{5}{2(2n-4)!}\int_X s_4(T_X)\,\omega^{2n-4}.
\]
Since $q(\omega)>0$, Proposition~\ref{prop:segre} gives
\[
 0<5760B'_2-1080B_2
   =\frac{90a}{n!}\binom n2\left(s^2+n+1-\frac{6D}{a}\right)
\]
and hence
\begin{equation}\label{eq:upper}
  \frac{6D}{a}<s^2+n+1 .
\end{equation}

\subsection{The largest Chern root}
\begin{proof}[Proof of Theorem~\ref{thm:C}]
Order the real roots given by Lemma~\ref{lem:real} so that $x\ge y$.
Recall $x+y=2t=s-n-1$. Evaluating \eqref{eq:roots} at zero gives
\begin{equation}\label{eq:constant}
 F_n(x)+F_n(y)+(a-2)F_n(t)=n+1 .
\end{equation}
We claim $y>-n$. Otherwise $x-y\ge s+n-1$, contradicting
\eqref{eq:upper} since $6/a\ge2$ and
$2(s+n-1)^2>s^2+n+1$ for $s\ge1$, $n\ge2$.

For $-k-1\le z\le-k$ with $0\le k\le n-1$ the first $k$ factors of
$\prod_{i=1}^n(z+i)$ have product of absolute value at most $k!$
and the rest at most $(n-k)!$. Thus
\[
 |F_n(z)|\le1\quad(-n\le z\le0),\qquad
 |F_n(z)|\le1/n\quad(-n\le z\le-1).
\]
If $x\le0$, the left side of \eqref{eq:constant} is at most $a<n+1$.

Let $H_*=\sum_{i=1}^n1/(i+1)\ge5/6$. If $x>1$, then $F_n(x)>n+1$,
and the term involving $t$ is nonnegative since in rank three $t$
is an integer greater than $-n$. We need only consider $y<-1$.
Now $(x-1)(1-y)$ is a positive integer because $x+y,xy\in\Z$.
Hence $x-1>1/(n+1)$. Expanding the product for $F_n(x)$ gives
\[
 F_n(x)-F_n(1)\ge(n+1)(x-1)H_*>H_*>1/n,
\]
which rules out \eqref{eq:constant}.

If $0<x<1$, then $y\le-1$. Otherwise $|xy|<1$ forces $y=0$,
contradicting $x+y\in\Z$. Thus $-n<t<0$ and the term involving $t$
vanishes. The positive integer $(1-x)(1-y)$ gives
$\eta=1-x>1/(n+1)$. Applying $1-v\le1/(1+v)$ to
$v=\eta/(i+1)$ and multiplying yields
\[
 F_n(1)-F_n(x)\ge\frac{(n+1)\eta H_*}{1+\eta H_*}
 >\frac{(n+1)H_*}{n+1+H_*}>\frac1n .
\]
The last inequality follows from $n\ge2$ and $H_*\ge5/6$.
Again $F_n(y)$ cannot make up the difference.

It follows that $x=1$ and $y\in\Z$. The remaining terms in
\eqref{eq:constant} are nonnegative and hence vanish. In rank two
write $y=-j$. In rank three write $t=-j$, so $y=-2j-1$.
In each case $j\ge1$. Substitution into \eqref{eq:roots} and
\eqref{eq:upper} proves \eqref{eq:two} and \eqref{eq:three}.
\end{proof}

\section{Low dimensions and splitting in rank two}\label{sec:low}

For fixed $n$, the left sides of the inequalities in
\eqref{eq:two} and \eqref{eq:three} increase with $j$, while the
right sides decrease as long as $s>0$. Thus in rank three we need
$32<(n-1)^2+n+1$, or $n\ge7$. Equality holds for $n=6$ and $j=1$,
which explains the need for strict positivity in
Proposition~\ref{prop:segre}. In rank two we need $12<(n+1)^2+n+1$,
or $n\ge3$. The values of $j$ allowed by these inequalities in
dimensions six through fourteen are
\[
\begin{array}{c|cc}
 \dim_\C X & a=2 & a=3\\ \hline
 6,8 & 1 & \varnothing\\
 10,12 & 1,2 & \varnothing\\
 14 & 1,2 & 1
\end{array}
\]
The entries are necessary conditions for existence.

\begin{proposition}\label{prop:split}
On the model of Proposition~\ref{prop:model}, if $a=2$, then
\[
 E\simeq\OO_{\PP^n}(1)\oplus\OO_{\PP^n}(-j),
\]
and $u-e$ is represented by a prime divisor of square $-2$.
\end{proposition}
\begin{proof}
By the proof of Theorem~\ref{thm:C}, the two numerical Chern roots are $1,-j$. Hence
$\gamma_1=1-j$, $\gamma_2=-j$ and
$4\gamma_2-\gamma_1^2=-(j+1)^2<0$. By the Bogomolov inequality
$E$ is slope unstable with respect to $H$. A saturated destabilizing
subsheaf of rank one is reflexive by the depth lemma, since its
quotient is torsion-free. On $\PP^n$ it is therefore a line bundle,
giving an exact sequence
\[
 0\longrightarrow\OO(r)\longrightarrow E
 \longrightarrow\mathcal I_Z(1-j-r)\longrightarrow0,
 \qquad 2r>1-j ,
\]
where $Z$ has codimension at least two. Locally the inclusion is a
pair of functions with no common divisor. Taking the wedge product
with this pair identifies the ideal of $Z$ with the ideal generated
by the two functions. If $\delta$ is the degree of the codimension-two
cycle of $Z$, comparison of second Chern classes gives
\[
 -j=r(1-j-r)+\delta,\qquad
 (2r-1+j)^2=(j+1)^2+4\delta.
\]
Since $\delta\ge0$ and $2r-1+j>0$, we get $r\ge1$.

The projection formula gives an effective divisor of class $u-re$.
By Proposition~\ref{prop:model} exactly one prime component has
$u$-coordinate one and it occurs with multiplicity one. The other
components have classes in $\Z_{>0}e$. Thus the distinguished
component has class $u-he$ for some $h\ge r$. Its square is $-2h$,
so the same proposition gives $h=1$. Hence $r=1$ and $\delta=0$.

If $Z$ were nonempty, each irreducible component would have
codimension at most two since its ideal is locally generated by two
elements. Saturation excludes divisorial components and $\delta=0$
excludes codimension two. The quotient is therefore $\OO(-j)$,
and the extension splits since $H^1(\PP^n,\OO(j+1))=0$.
\end{proof}

\section{Nonreal zeros}\label{sec:zeros}

\begin{corollary}\label{cor:two}
Suppose that \eqref{eq:hyp} holds with $a=2$ and $n\ge2$. After
removing the factors $\prod_{k=2}^{n-j}(T+2k)$ from $P_X(T)$,
the remaining $j+1$ zeros, counted with multiplicity, lie on
$\operatorname{Re} T=-s$. At most one of them is real.
In particular $P_X$ has a nonreal zero.
\end{corollary}
\begin{proof}
Since $-j>-n$, factoring the two summands in \eqref{eq:two} gives
\[
 n!P(z)=\prod_{k=2}^{n-j}(z+k)
 \left(\prod_{k=n-j+1}^{n+1}(z+k)+\prod_{k=1-j}^{1}(z+k)\right),
\]
where an empty product is one. The indices in the last two products
correspond under $k\mapsto s-k$. Set $w=z+s/2$ and
$\lambda_k=k-s/2\ge(n-j)/2>0$ for $n-j+1\le k\le n+1$.
The expression in parentheses is
\[
 R(w)=\prod_k(w+\lambda_k)+\prod_k(w-\lambda_k).
\]
For $\operatorname{Re} w>0$ each factor in the first product has
larger modulus than its counterpart in the second. The reverse holds
for $\operatorname{Re}w<0$. Hence all zeros lie on the imaginary
axis. If $j+1$ is even, $R(0)\ne0$. If $j+1$ is odd, $R(0)=0$ and
$R'(0)=2(\prod_k\lambda_k)\sum_k\lambda_k^{-1}>0$.
Since $j+1\ge2$, there is at least one nonreal conjugate pair.
The assertion follows on setting $T=2z$.
\end{proof}

For $n=3$ and $a=2$ the only possibility is
\[
 P(z)=\binom{z+4}3+\binom{z+2}3
     =\frac{(z+2)((z+2)^2+2)}{3}.
\]
Thus the zeros of $P_X$ are $-4$ and $-4\pm2\sqrt2\,\mathrm i$.
This leaves only $n_X=4$ among the four possibilities in
\cite[Proposition~4.4]{Deb}.

\begin{corollary}\label{cor:three}
Suppose that \eqref{eq:hyp} holds with $a=3$ and $n\ge3$.
Then $P_X$ has exactly $2(j+1)$ nonreal zeros, counted with multiplicity.
\end{corollary}
\begin{proof}
Put $h=j+1$, $c=(n-1)/2$ and $w=z+s/2$. We have $n\ge2h$ since
$-2j-1>-n$. Equation~\eqref{eq:three} gives
\[
 n!P(z)=\sum_{\epsilon=-1}^{1}\prod_{k=-c}^{c}(w+k+\epsilon h),
\]
where the indices in each product increase by one. Factor out
$\prod_{k=-c+h}^{c-h}(w+k)$, of degree $n-2h$. For
$\lambda_i=c-h+i$, $1\le i\le h$, the residual polynomial is even,
of degree $2h$, and equals $A(w)+B(w)+C(w)$, where
\[
 \begin{aligned}
 A(w)&=\prod_{i=1}^h(w+\lambda_i)(w+\lambda_i+h),\\
 B(w)&=\prod_{i=1}^h(w-\lambda_i)(w+\lambda_i),\qquad C(w)=A(-w).
 \end{aligned}
\]
We show that this sum is positive on the real axis. By evenness
take $w\ge0$. We have $\lambda_1\ge1/2$ and $A(w)>0$.
If $w<\lambda_1$, then $C(w)>0$ and $|B(w)|<A(w)$.
If $w\ge\lambda_h+h$, all three terms are nonnegative.

For $\lambda_1\le w\le\lambda_h+h$, comparison of the individual
factors gives, for every $i$,
\[
 \max\left\{\frac{|B(w)|}{A(w)},\frac{|C(w)|}{A(w)}\right\}
       \le\frac{|w-\lambda_i|}{w+\lambda_i}.
\]
Indeed, for $B$ the corresponding denominator is even larger,
$w+\lambda_i+h$, and every other ratio is at most one.
If $w\le\lambda_h$, take a nearest $\lambda_i$. Then
$d=|w-\lambda_i|\le1/2$ and $w+\lambda_i\ge1+d$,
so the right side is at most $1/3$. If $w\ge\lambda_h$, take
$i=h$. The bound becomes
\[
 \frac{h}{2\lambda_h+h}\le\frac{h}{3h-1}<\frac12
\]
since $h\ge2$. In both cases $|B(w)|+|C(w)|<A(w)$.
The residual polynomial therefore has no real zero, while all
zeros of the common factor are real.
\end{proof}

\subsection{Relation to the conjecture of Beckmann and Song}
Suppose \eqref{eq:hyp} holds with $1\le a\le n$.
If $P_X$ has only real zeros, Corollaries~\ref{cor:two}
and~\ref{cor:three} exclude $a=2,3$.
A manifold realizing either case would therefore contradict
\cite[Conjecture~5.1(1)]{BS}. If the $n$ zeros of $P_X$ are distinct
consecutive negative even integers as predicted by \cite[Conjecture~5.1(2)]{BS},
Theorem~\ref{thm:B} gives $P(z)=aF_n(z+d)$ for some integer $d\ge0$.
Then $aF_n(d)=n+1$. The value $d=0$ would force $a=n+1$, and
$d\ge2$ would give $F_n(d)>n+1$. Hence $d=1$ and $a=1$.

\section*{AI disclosure}
GPT-6.3 Astra provided the proof. The authors revised and formalized it.


\begin{thebibliography}{99}
\bibitem{Baji}
B. Baji, \emph{Classification of compact hyper-K\"ahler manifolds},
\href{https://hexagonmath.org/2612.01826v1}{Hexagon 2612.01826v1} (2026).

\bibitem{BS}
T. Beckmann and J. Song,
\emph{Second Chern class and Fujiki constants of hyperk\"ahler manifolds},
\href{https://doi.org/10.1007/s13366-026-00869-3}{Beitr. Algebra Geom.
\textbf{67} (2026), 941--974}, \arxiv{2201.07767}.

\bibitem{Deb}
O. Debarre, \emph{Numerical invariants of hyper-K\"ahler manifolds},
with an appendix by C. Jiang, \arxiv{2506.04177} (2025).

\bibitem{DHMV}
O. Debarre, D. Huybrechts, E. Macr\`i, and C. Voisin,
\emph{Computing Riemann--Roch polynomials and classifying
hyper-K\"ahler fourfolds},
\href{https://doi.org/10.1090/jams/1016}{J. Amer. Math. Soc.
\textbf{37} (2024), 151--185}, \arxiv{2201.08152}.

\bibitem{EM}
P. Engel and M. Mauri, \emph{Hyperk\"ahler SYZ conjecture},
\arxiv{2610.12277v2} (2026).

\bibitem{FWWZ}
J. Fu, B. Wang, S. Wang, and Z. Zheng,
\emph{A sharp bound for the second Betti number of hyperk\"ahler sixfolds},
\arxiv{2610.15803v2} (2026).

\bibitem{Huy}
D. Huybrechts, \emph{Erratum to \textquotedblleft Compact hyperk\"ahler manifolds:
basic results\textquotedblright}, \href{https://doi.org/10.1007/s00222-002-0280-5}{Invent. Math.
\textbf{152} (2003), 209--212}, \arxiv{math/0106014}.

\bibitem{KV}
L. Kamenova and M. Verbitsky, \emph{Lagrangian fibrations on hyperkahler
manifolds have no multiple fibers in codimension one},
\arxiv{2609.14804} (2026).

\bibitem{KOS}
Y.-J. Kim, K. Oguiso, and E. Shinder, \emph{Obstructions for codimension
one multiple fibers of Lagrangian and Calabi--Yau fibrations},
\arxiv{2608.10102} (2026).

\bibitem[L26]{L26}
J. Liu, \emph{Proof of the Debarre conjecture on small mixed
intersection numbers of hyper-K\"ahler manifolds},
\href{https://jihaoliu.org/abs/2612.0141v1/}{liuxiv:\nolinkurl{2612.0141v1}} (2026).

\bibitem{Liu}
Z. Liu, \emph{Local structure of finite morphisms from smooth varieties},
\arxiv{2612.27890v2} (2026).

\bibitem{LiuOrb}
Z. Liu, \emph{Smoothness criterion for Fano orbifolds and bases of
Lagrangian fibrations}, \arxiv{2610.20496v2} (2026).

\bibitem{Survey}
E. Markman, \emph{A survey of Torelli and monodromy results for
holomorphic-symplectic varieties}, in
\href{https://doi.org/10.1007/978-3-642-20300-8_15}{\emph{Complex and
Differential Geometry}}, Springer Proc. Math. \textbf{8}, Springer,
Heidelberg, 2011, 257--322, \arxiv{1101.4606}.

\bibitem{Mark}
E. Markman, \emph{Prime exceptional divisors on holomorphic symplectic
varieties and monodromy-reflections},
\href{https://doi.org/10.1215/21562261-2081243}{Kyoto J. Math.
\textbf{53} (2013), 345--403}, \arxiv{0912.4981}.

\bibitem{Mat}
D. Matsushita, \emph{Equidimensionality of Lagrangian fibrations on
holomorphic symplectic manifolds}, Math. Res. Lett. \textbf{7} (2000),
389--391.

\bibitem{MZ}
D. Matsushita and D.-Q. Zhang, \emph{Zariski $F$-decomposition and
Lagrangian fibration on hyperk\"ahler manifolds},
\href{https://doi.org/10.4310/MRL.2013.v20.n5.a11}{Math. Res. Lett.
\textbf{20} (2013), 951--959}, \arxiv{0907.5311}.

\bibitem{Xu}
Z. Xu, \emph{Finite covers and quotient singularities},
\arxiv{2612.24504v2} (2026).
\end{thebibliography}
\end{document}